\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amssymb,graphicx,microtype}
\usepackage[a4paper,textwidth=152mm,textheight=239mm,top=28mm,hcentering,
  headheight=14pt,headsep=9mm,footskip=12mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Twelve black squares suffice for Langton's ant to avoid the highway},
  pdfauthor={Peiyuan Cai}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Z}{\mathbb{Z}}
\title[Twelve black squares for Langton's ant]{Twelve black squares suffice for\\
  Langton's ant to avoid the highway}
\author[Peiyuan Cai]{Peiyuan Cai\\
  \NoCaseChange{\href{mailto:peiyuancai@icloud.com}{\texttt{peiyuancai@icloud.com}}}}
\date{December 24, 2026}

\begin{document}
\begin{abstract}
Earlier work shows that Langton's ant needs at least three initially black
squares to avoid the standard 104-step highway. We give an example in which
the ant follows an expanding spiral. We prove in Lean~4 that its turns are
not eventually periodic, establishing an upper bound of twelve.
\end{abstract}
\maketitle
\vspace{-18pt}

\section{The configuration}
In 1986 Langton described a ``virtual ant''~\cite[$\S$11.2]{langton}. On $\Z^2$ it turns
right on white and left on black, flips the colour of its square and steps
forward. Every trajectory is unbounded~\cite{bt}. Gale~\cite[p.~55]{gale}
gives a proof due to Kong and Cohen.

On an all-white board the ant eventually repeats a block of 104 turns, building
the diagonal highway Propp observed~\cite[p.~55]{gale}.
Must this happen with finitely many black squares~\cite[$\S$1.2]{gmg}?
Hao Ke~\cite{ke} proved this for one square and imfinn~\cite{two} for at most
two, giving a lower bound of three. Qunxing~\cite{three} reports a computer-assisted proof
for three squares.\footnote{The cited version does not include a full Lean formalization.}

Gundersen~\cite{gundersen} disproved the conjecture with a spiral starting
from 741 black squares. Morihara~\cite{morihara} reached the same spiral from 385.
Kawaguchi and HIVE~\cite{kawaguchi} described a related spiral in pairs of laps.
We started from offroad-ant's 97-square example~\cite{offroad} and adapted
its double-lap construction and Lean proof to different corners and joins.

\begin{theorem}\label{thm:ant}
Start the ant at the origin facing north, with east and north as the positive
coordinate directions. Colour the following squares black and all others white:
\[
\begin{array}{rrrrrr}
(-2,1)&(1,9)&(1,11)&(2,-11)&(2,-3)&(2,0)\\
(2,11)&(3,-10)&(4,10)&(9,-2)&(9,4)&(11,-1).
\end{array}
\]
For every positive integer $P$ there are arbitrarily late times $t$ at which
the turns at $t$ and $t+P$ differ. In particular, the ant never settles into
the standard highway.
\end{theorem}

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{configuration.pdf}\par
\smallskip
\makebox[.31\linewidth]{$t=0$}\hfill
\makebox[.31\linewidth]{$t=17{,}393$}\hfill
\makebox[.31\linewidth]{$t=52{,}289$}\par
\caption{The ant (dot) and the black squares at three scales.}
\label{fig:boards}
\end{figure}

We reduced fourteen squares to twelve by rerouting the ant through the
southern part of the board, keeping all 83 entries into that region in order.
\newpage
\section{The proposed walk}

After $17{,}393$ steps the ant is at $(33,4)$ facing east. The next
$4{,}536$ turns take it twice around the frame in Figure~\ref{fig:boards}.
We call two such circuits a \emph{double lap}~\cite{offroad}.
Let $Q_m$ be the sequence of turns in double lap $m$, counting from $m=0$.
Let $V$ be the first 32 turns of $Q_0$ and write $V^n$ for $n$ copies of $V$.
In segment $i$, the table gives the initial number $a_i$ of copies of $V$
and the length $|W_i|$ of the fixed word that follows them. We claim that
\begin{equation}\label{eq:word}
 Q_m=V^{a_1+m}W_1\,V^{a_2+m}W_2\cdots V^{a_{16}+m}W_{16}.
\end{equation}
To recover $W_1,\ldots,W_{16}$, read $Q_0$ from left to right. In column $i$,
check the next $32a_i$ turns against $V^{a_i}$, then take the next $|W_i|$ turns as $W_i$.
\[
\setlength{\arraycolsep}{3.6pt}
\begin{array}{r|rrrrrrrrrrrrrrrr}
a_i &6&4&8&6&3&6&4&6&5&5&7&6&5&6&4&6\\
|W_i|&69&76&69&32&203&44&211&44&181&44&181&32&211&76&203&76
\end{array}
\]
Each copy of $V$ moves the ant four squares to its left without changing
its heading. Adding one copy to each run gives $|Q_m|=4536+512m$.
Start $Q_m$ at $(33+4m,4)$ facing east. For $m=0,1$ it ends at
$(37+4m,4)$ facing east, exactly where $Q_{m+1}$ starts. This holds for
all $m$ because the headings stay the same and the endpoints are affine
functions of $m$.

\subsection*{Matching visits}
For the moment, trace $Q_m$ without looking at the colours.
At each square $z$, list the turns there in order and call the list $T_m(z)$.
To compare successive double laps, fold the plane by a map $f$. Leave $x$
fixed in $[-19,18)$ and $y$ in $[-13,19)$. Move each coordinate outside
its interval four units towards zero.

\begin{lemma}\label{lem:fold}
For every $m\ge0$ and $z\in\Z^2$, we have $T_{m+1}(z)=T_m(f(z))$.
\end{lemma}
\begin{proof}
Label the positions of $W_i$ individually. Give the 32 positions of $V$
another 32 labels, reusing them in every copy of $V$ in this segment.
Use fresh labels for each segment. Fix one label and let $E_m$ be the set
of squares where it occurs in $Q_m$. For $W_i$ this is a single square.
For $V$ it is a row or column of $a_i+m$ squares spaced four units apart.
In both cases the endpoints are affine in $m$ and their coordinates keep
the same residues modulo four.

For instance, the first letter of $V$ in the first segment gives
\[
 E_0=\{33\}\times\{4,8,12,16,20,24\},\qquad
 E_1=\{37\}\times\{4,8,12,16,20,24,28\}.
\]
The fold sends $37$ to $33$ and the seven heights to $4,8,12,16,16,20,24$.
Thus $E_1=f^{-1}(E_0)$, with an extra copy at the fold.

We checked $E_1=f^{-1}(E_0)$ for all $16\cdot32+\sum_i|W_i|=2264$
labels by tracing $Q_0$ and $Q_1$. For each $z\in E_0$, only the nine
points in $z+\{-4,0,4\}^2$ can map to $z$.

To see why checking $Q_0$ and $Q_1$ suffices, consider one coordinate at a time.
Within a residue class modulo four, let $\ell,h$ be the first and last
fixed points. The fold moves every point outside $[\ell,h]$ one place
inwards. It is nondecreasing and onto, so the preimage of an interval
$[p,q]$ in this class has endpoints
\[
 p'=\begin{cases}p-4&p\le \ell,\\p&\ell<p\le h,\\p+4&p>h,\end{cases}
 \qquad
 q'=\begin{cases}q-4&q<\ell,\\q&\ell\le q<h,\\q+4&q\ge h.\end{cases}
\]
Each endpoint stays in the same case at every iteration. Since $E_0$ is
a product of two such intervals, the endpoints of $(f^m)^{-1}(E_0)$ are
affine in $m$. They agree with those of $E_m$ at $m=0,1$, hence for all $m$.

It remains to check the order of visits. Let $u\ne0$ be the displacement
of one copy of $V$ and $s$ the shift of the run's start from $Q_m$ to
$Q_{m+1}$. A label occurs at most once per square. If it occurs at $f(z)$
in copy $j$ and at $z$ in copy $j'$, then $(j'-j)u=z-f(z)-s$.
Thus all matching letters shift by the same number of copies. Their order
is unchanged, as is the order of the fixed words and segments.
\end{proof}

\newpage
\section{Why the ant follows the walk}

\begin{proof}[Proof of Theorem~\ref{thm:ant}]
We use Gundersen's comparison of visits~\cite{gundersen}. At each square
the first turn must agree with its initial colour and later turns must alternate.
These conditions suffice. At the first wrong turn, all earlier visits would
have gone as planned, so the colour would force the prescribed turn.

\medskip
\noindent\emph{The first comparison.}
Let $R_m$ be the set of squares visited in $Q_m$ and $B_m$ the set of
black squares after $t_m=17{,}393+\sum_{i=0}^{m-1}|Q_i|$ actual steps.
Let $D$ be the symmetric difference of $B_1$ and $f^{-1}(B_0)$,
and let $S$ collect the successive images of $D$ under $f$.
\[
 D=B_1\mathbin{\triangle} f^{-1}(B_0),\qquad
 S=\bigcup_{r\ge1}f^r(D).
\]
Starting at $f(z)$ for each $z\in D$, we fold until both coordinates
reach their fixed intervals. This finite calculation gives
\[
 |R_0|=1600,\qquad |D|=283,\qquad |S|=361,\qquad S\cap R_0=\varnothing .
\]
Thus no later double lap visits $D$. If $Q_r$ visited $z\in D$ for some
$r\ge1$, applying Lemma~\ref{lem:fold} $r$ times would place $f^r(z)$
in both $S$ and $R_0$.

\medskip
\noindent\emph{Induction.}
Put $U_m=\bigcup_{r\ge m}R_r$. We prove that the ant follows
the proposed walk through $Q_m$ and that
\begin{equation}\label{eq:invariant}
 z\in B_{m+1}\quad\Longleftrightarrow\quad f(z)\in B_m
 \qquad (z\in U_{m+1}).
\end{equation}
For $m=0$, we have already traced $Q_0$ and shown that $D\cap U_1=\varnothing$.

Suppose the claim holds for $m$. The ant is now in position to start $Q_{m+1}$.
For each $z\in R_{m+1}$, equation~\eqref{eq:invariant} gives the same
starting colour at $z$ as at $f(z)$ one double lap earlier.
Lemma~\ref{lem:fold} gives the same list of turns. The list passed the
local test at $f(z)$, so it passes at $z$ too. The ant follows $Q_{m+1}$.

For every $z\in U_{m+2}
\subseteq U_{m+1}$, the two lists have the same length, even if both are
empty. The colours therefore flip equally often and still agree at the end.
This gives~\eqref{eq:invariant} for $m+1$.

\medskip
\noindent\emph{Nonperiodicity.}
Suppose the turns eventually repeat with period $P>0$. Take $m\ge P$
large enough that $Q_m$ lies entirely in the periodic part. It begins
with $V^{6+m}W_1$. The seventh turn of $W_1$ is right. Exactly $32P$
steps earlier we find the seventh turn of a copy of $V$, which is left.
A period of $P$ would make these turns equal.
\end{proof}

\medskip
\noindent{\small\textsc{Verification.}
The script \texttt{check\_note.py} repeats the finite checks using only the
data in this note. In \texttt{Counterexample.lean} (Lean 4.33.0),
\texttt{Langton.partner} proves Lemma~\ref{lem:fold} by checking inequalities
for each segment. Theorem~\ref{thm:ant} follows from \texttt{Langton.cells\_count} and
\texttt{Langton.never\_periodic}.\par}
\smallskip
\noindent{\small\textsc{AI use.}
We set the research direction and wrote the manuscript with OpenAI Codex,
which wrote the code and adapted the Lean proof under our guidance.\par}

\end{document}